\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}

\hypersetup{
  pdftitle={Circular chromatic numbers of some small iterated Mycielskians and Schrijver graphs},
  pdfauthor={Tejasvi Singh Tomar}
}

\newcommand{\KG}{\mathrm{KG}}
\newcommand{\SG}{\mathrm{SG}}
\newcommand{\cc}{\chi_c}
\newcommand{\Z}{\mathbb{Z}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{question}[theorem]{Question}
\theoremstyle{definition}

\theoremstyle{remark}

\title[Circular chromatic numbers of small Mycielskians and Schrijver graphs]{Circular chromatic numbers of some small iterated Mycielskians and Schrijver graphs}
\author{Tejasvi Singh Tomar}
\date{December 2026}

\begin{document}

\begin{abstract}
We determine the circular chromatic number in several open cases concerning iterated Mycielskians. First, $\cc(M^3(K_6))=9$; this settles the last open case with $t=3$ of the conjecture of Chang, Huang and Zhu that $\cc(M^t(K_n))=n+t$ for $n\ge t+2$, and determines a value singled out as open by Bamberg, Corr, Devillers, Hawtin, Pivotto and Swartz. Second, $\cc(M(\KG(m,2)))=\chi(M(\KG(m,2)))=m-1$ for $m=6,8,10$; together with results of Simonyi and Tardos and of Alishahi and Hajiabolhassan this answers a question of Alishahi and Hajiabolhassan affirmatively for the Mycielskian $M(\KG(m,2))$ of every Kneser graph $\KG(m,2)$. We also show $\cc(M^2(\KG(7,2)))=7$, the first open case of the same question for twice-iterated Mycielskians of $\KG(m,2)$. For Schrijver graphs $\SG(n,k)$ with odd chromatic number $t=n-2k+2$ we show $\cc(\SG(9,3))=9/2$ and $\cc(\SG(13,4))\le13/2$. With the homomorphism $\SG(n,k)\to\SG(n-2,k-1)$ this gives $\cc(\SG(2k+3,k))=5$ if and only if $k\le2$, and $\cc(\SG(2k+5,k))<7$ for all $k\ge4$, which lowers the known thresholds for $\cc<t$ from $n\ge65$ to $n\ge9$ ($t=5$) and from $n\ge217$ to $n\ge13$ ($t=7$). We conjecture that the least $n(k)$ such that $\cc(\SG(n,k))=\chi(\SG(n,k))$ for all $n\ge n(k)$ is $4k-2$. The proofs combine Guichard's characterisation of $\cc(G)<\chi(G)$ by acyclic tight digraphs, a simple lemma on twins in Mycielskians, explicit colourings, and SAT computations with independently checked unsatisfiability certificates.
\end{abstract}

\maketitle

\section{Introduction}

For integers $p\ge 2q\ge 2$, a $(p,q)$-colouring of a graph $G$ is a map $c:V(G)\to\Z_p$ with $q\le |c(u)-c(v)|_p$ for every edge $uv$, where the difference is taken in $\Z_p$ and $|x|_p=\min(x,p-x)$ for $x$ represented in $\{0,\dots,p-1\}$. The circular chromatic number is $\cc(G)=\min\{p/q: G \text{ has a } (p,q)\text{-colouring}\}$~\cite{Vince,Zhu-survey}; it satisfies $\chi(G)-1<\cc(G)\le\chi(G)$. Equivalently, a $(p,q)$-colouring of $G$ is a homomorphism from $G$ to the circular clique $K_{p/q}$, the graph with vertex set $\Z_p$ in which $i$ and $j$ are adjacent if $|i-j|_p\ge q$. The Mycielskian $M(G)$ of a graph $G$ with vertex set $V$ has vertex set $V\cup V'\cup\{z\}$, where $V'=\{v':v\in V\}$; its edges are those of $G$, the edges $u'v$ for $uv\in E(G)$, and the edges $v'z$ for $v\in V$. We call $v'$ the twin of $v$ and $z$ the root. Mycielski~\cite{Mycielski} showed $\chi(M(G))=\chi(G)+1$. We write $M^t(G)$ for the $t$-fold iterate.

Chang, Huang and Zhu~\cite{CHZ} conjectured that $\cc(M^t(K_n))=\chi(M^t(K_n))=n+t$ whenever $n\ge t+2$, and proved it for $t\le 2$. D.~D.-F.~Liu~\cite{Liu04} proved it for $t\ge 2$ and $n\ge 2^{t-1}+2t-2$, improving a bound of Hajiabolhassan and Zhu~\cite{HZ-Myc}, and Simonyi and Tardos~\cite[Corollary~20]{ST} proved it whenever $n+t$ is even; further results on Mycielski graphs of complete graphs and on general Mycielskians are in~\cite{Fan,HLiu06a,HLiu06b,MaCai}. For $t=3$ the results of~\cite{CHZ,Liu04,ST} leave exactly one case, $n=6$; the account of the state of the art in~\cite{MaCai} does not list it as settled, and in 2018 Bamberg et al.~\cite{BCDHPS} still described the determination of $\cc(M^3(K_6))$ as ``one prominent open problem'' in circular colouring, and conjectured that the circular altitude of $M^3(K_6)$ is $9$, which would imply $\cc(M^3(K_6))=9$.

\begin{theorem}\label{thm:M3K6}
$\cc(M^3(K_6))=9$. Thus the Chang--Huang--Zhu conjecture holds for all $t\le 3$.
\end{theorem}

Theorem~\ref{thm:M3K6} does not decide the circular-altitude conjecture of~\cite{BCDHPS}, since the circular altitude is only a lower bound for $\cc$.

The Kneser graph $\KG(m,n)$ has the $n$-subsets of $\{1,\dots,m\}$ as vertices, two of them being adjacent if they are disjoint. We have $\chi(\KG(m,n))=m-2n+2$~\cite{Lovasz} and $\cc(\KG(m,n))=\chi(\KG(m,n))$~\cite{Chen}. Alishahi and Hajiabolhassan~\cite{AH} asked:

\begin{question}[{\cite[Question~2]{AH}}]\label{q:AH}
Let $m,n,t$ be non-negative integers with $m>2n$ and $0\le t\le m-2n$. Is it true that $\cc(M^t(\KG(m,n)))=\chi(M^t(\KG(m,n)))$?
\end{question}

The answer is affirmative when $m+t$ is even, by the results of Simonyi and Tardos~\cite{ST} (as noted in~\cite{AH}): $\KG(m,n)$ contains the Schrijver graph $\SG(m,n)$, which has the same chromatic number~\cite{Schrijver} and whose neighbourhood complex is homotopy equivalent to a sphere~\cite{BdL}; hence $M^t(\SG(m,n))$ is strongly topologically $(m-2n+2+t)$-chromatic by Stiebitz's theorem~\cite[Proposition~9]{ST}, and~\cite[Theorem~6]{ST} gives, since $M^t(\SG(m,n))$ is a subgraph of $M^t(\KG(m,n))$, $\cc(M^t(\KG(m,n)))\ge\cc(M^t(\SG(m,n)))\ge m-2n+2+t=\chi(M^t(\KG(m,n)))$ whenever $m+t$ is even. Alishahi and Hajiabolhassan~\cite[Theorem~4]{AH} proved it whenever $m\ge 2n^2(n-1)+\min\{2^{t+1}-2,2t+3\}\,n-\min\{0,2n-t-3\}$ For $t\le2$ the minimum equals $2^{t+1}-2$, so the variant $2t+2$ of the second term found in its proof gives the same thresholds. For $n=2$ and $t=1$ the threshold is $8+4-0=12$, so the open cases were $m\in\{6,8,10\}$.

\begin{theorem}\label{thm:KG}
$\cc(M(\KG(m,2)))=m-1$ for $m=6,8,10$. In particular, Question~\ref{q:AH} has an affirmative answer for $n=2$, $t=1$ and all $m\ge 5$.
\end{theorem}

For $n=2$ and $t=2$, Theorem~4 of~\cite{AH} requires $m\ge 8+12+1=21$, and the result of~\cite{ST} covers even $m$; since $t\le m-2n$ forces $m\ge 6$, the open cases are $m\in\{7,9,\dots,19\}$. We settle the first of them.

\begin{theorem}\label{thm:t2}
$\cc(M^2(\KG(7,2)))=7$.
\end{theorem}

Theorems~\ref{thm:M3K6}, \ref{thm:KG} and~\ref{thm:t2} are proved by reduction to finitely many SAT instances whose unsatisfiability is certified by clausal proofs checked with independent proof checkers. The reduction rests on Guichard's criterion (Lemma~\ref{lem:guichard}); a short structural lemma about twins (Lemma~\ref{lem:twin}) and standard symmetry breaking make the instances small. Section~\ref{sec:prelim} collects the lemmas, Section~\ref{sec:enc} describes the encodings and why they are sound, and Section~\ref{sec:comp} reports the computations.

In Section~\ref{sec:sg} we turn to Schrijver graphs $\SG(n,k)$ with odd chromatic number $t=n-2k+2$, for which $\cc(\SG(n,k))<t$ is possible. We show $\cc(\SG(9,3))=9/2$ (Theorem~\ref{thm:sg5}) and $\cc(\SG(13,4))\le13/2$ (Theorem~\ref{thm:sg7}). With the homomorphism $\SG(n,k)\to\SG(n-2,k-1)$ of Lemma~\ref{lem:delta} this gives $\cc(\SG(2k+3,k))<5$ for all $k\ge3$ and $\cc(\SG(2k+5,k))<7$ for all $k\ge4$; previously $\cc<t$ was known for $t=5$ and $t=7$ only when $n\ge65$ and $n\ge217$, respectively~\cite{ST}. The upper bounds in Section~\ref{sec:sg} are given by explicit colourings.

\section{Two lemmas}\label{sec:prelim}

For a proper colouring $c:V(G)\to\Z_k$, the \emph{tight digraph} $D_c$ has an arc $u\to v$ for every edge $uv$ with $c(v)=c(u)+1$ in $\Z_k$.

\begin{lemma}[Guichard~\cite{Guichard}; see also~\cite{Zhu-survey}]\label{lem:guichard}
Let $\chi(G)=k$. Then $\cc(G)<k$ if and only if $G$ has a proper $k$-colouring $c$ for which $D_c$ is acyclic.
\end{lemma}

Every directed cycle of $D_c$ contains an arc $u\to v$ with $c(u)=k-1$ and $c(v)=0$, which we call a \emph{wrap arc}. Hence $D_c$ is acyclic if and only if there is a function $h:V(G)\to\Z_{\ge0}$ with $h(v)\ge h(u)$ on every non-wrap arc and $h(v)\ge h(u)+1$ on every wrap arc: if such $h$ exists, $c(v)+k\,h(v)$ strictly increases along arcs; conversely, if $D_c$ is acyclic, let $h(v)$ be the maximum number of wrap arcs on a directed path ending at $v$. Along a directed path the colour increases by $1$ (mod $k$) at every arc, so wrap arcs occur at every $k$-th arc; a path has at most $|V(G)|-1$ arcs, hence $h\le\lceil(|V(G)|-1)/k\rceil$.

\begin{lemma}[twins]\label{lem:twin}
Let $G=M(H)$ with root $z$, and let $c$ be a proper $k$-colouring of $G$ with $c(z)=0$ and $D_c$ acyclic. Define $c'$ by $c'(v')=c(v)$ for every $v\in V(H)$ with $c(v)\notin\{0,1,k-1\}$, and $c'=c$ elsewhere. Then $c'$ is a proper $k$-colouring and $D_{c'}$ is acyclic.
\end{lemma}

\begin{proof}
The neighbourhood of $v'$ is $N_H(v)\cup\{z\}$, and $c(v)$ differs from every colour on $N_H(v)$ and from $c(z)=0$; twins are pairwise non-adjacent, so $c'$ is proper. If $c'(v')=c(v)\notin\{1,k-1\}$ then there is no arc between $v'$ and $z$ in $D_{c'}$, and the arcs of $D_{c'}$ between $v'$ and a vertex $a\in N_H(v)$ are exactly the arcs of $D_c$ between $v$ and $a$. All other arcs of $D_{c'}$ belong to $D_c$, because they join vertices whose colours did not change. Given a directed cycle of $D_{c'}$, replace each recoloured twin $v'$ on it by $v$; since $D_{c'}$ has no arc between $v'$ and $z$, both neighbours of $v'$ on the cycle lie in $N_H(v)\subseteq V(H)$, whose colours are unchanged, so we obtain a closed directed walk of positive length in $D_c$, hence a directed cycle in $D_c$, a contradiction.
\end{proof}

Lemma~\ref{lem:twin} is the analogue, for $k$-colourings and tight digraphs, of a lemma of Fan~\cite{Fan} (see~\cite[Lemma~A]{AH}) and of H.~Liu~\cite{HLiu06a} (quoted as~\cite[Lemma~3]{MaCai}) on $(k,d)$-colourings of Mycielskians attaining $\cc$.

\section{Encodings and symmetry breaking}\label{sec:enc}

Fix $G$ with $\chi(G)=k$. The formula $F(G,k)$ has Boolean variables $x_{v,i}$ ($v\in V(G)$, $i\in\Z_k$) with exactly-one constraints per vertex and $\neg x_{u,i}\vee\neg x_{v,i}$ for every edge $uv$ and colour $i$. It has arc variables $a_{uv}$ (non-wrap) and $w_{uv}$ (wrap) for each ordered adjacent pair, forced by $x_{u,i}\wedge x_{v,i+1}\to a_{uv}$ ($i\le k-2$) and $x_{u,k-1}\wedge x_{v,0}\to w_{uv}$. Finally, an order encoding of $h$ with $L=\lceil(|V|-1)/k\rceil+1$ levels, $y_{v,j}\equiv[h(v)\ge j]$, imposes $a_{uv}\wedge y_{u,j}\to y_{v,j}$, $w_{uv}\to y_{v,1}$, $w_{uv}\wedge y_{u,j}\to y_{v,j+1}$ and $w_{uv}\to\neg y_{u,L}$. By the discussion after Lemma~\ref{lem:guichard}, $F(G,k)$ is satisfiable if and only if $\cc(G)<k$. We add the following constraints, each of which preserves satisfiability.

\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item \emph{Rotation.} $c(z)=0$ for the root $z$ of the last Mycielski step (colour rotations preserve $D_c$).
\item \emph{Reflection.} The map $i\mapsto -i$ preserves properness, reverses all arcs of $D_c$ and fixes colour $0$. For $M^t(K_n)$ with $t\ge2$ we require $c(w)\le\lfloor k/2\rfloor$, where $w$ is the root of the $(t-1)$-st Mycielski step; in our run without (S4) we used instead the twin of that root in the last step, which is adjacent to $z$ and likewise fixed by all automorphisms used in (S3) (either choice is sound). For $M^t(\KG(m,2))$ the reflection is instead added as a further generator in the lex-leader constraints of (S3).
\item \emph{Automorphisms.} For $M^t(K_n)$: the automorphisms of $K_n$ extend to $M^t(K_n)$ fixing all roots, and the base clique receives distinct colours, so we may require $c(b_0)<\dots<c(b_{n-1})$ for the base vertices. For $M^t(\KG(m,2))$: the symmetric group $S_m$ acts on $\KG(m,2)$, and each permutation lifts through the $t$ Mycielski steps (acting on twins as on the original vertices and fixing all roots) to an automorphism of $M^t(\KG(m,2))$ that maps $V(H)$ to itself, where $H=M^{t-1}(\KG(m,2))$ is the graph to which the last step is applied. We add lex-leader constraints~\cite{CGLR} for the lifts of the adjacent transpositions and of the $m$-cycle, and for the colour reflection, restricted to the variables $x_{v,i}$ with $v\in V(H)$.
\item \emph{Twins.} $x_{v,i}\to x_{v',i}$ for $v\in V(H)$ and $2\le i\le k-2$, by Lemma~\ref{lem:twin}.
\end{enumerate}

Here $H$ denotes the graph to which the last Mycielski step is applied, so $G=M(H)$; the vertices of $H$ come first in the variable order, and the lifted automorphisms map $V(H)$ to itself. Consequently the generators (lifted automorphisms and the reflection) map the variables $x_{v,i}$, $v\in V(H)$, onto themselves, so the $H$-part of the transformed colouring depends only on the $H$-part of the original; this is what makes the truncated lex-leader constraints sound~\cite{CGLR}. Starting from an arbitrary acyclic colouring, apply in this order a rotation (to obtain (S1)), a reflection if needed, an automorphism (sorting the base clique, respectively making the colouring lex-minimal on the $H$-part within the orbit of the group generated by the lifted automorphisms and the reflection, which fixes $c(z)=0$), and the recolouring of Lemma~\ref{lem:twin}. Each step preserves properness and acyclicity, and later steps do not change what earlier constraints refer to: automorphisms fix all roots, and the recolouring changes only twins in the last step, which lie outside $V(H)$ and are different from $z$ and from $w$ (when (S4) is used, $w\in V(H)$). Hence the resulting colouring satisfies (S1)--(S4).

\section{Computations}\label{sec:comp}

All instances were solved with the SAT solver CaDiCaL, version~3.0.1 (see~\cite{CaDiCaL2} for version~2.0), single-threaded. Unsatisfiability proofs were written in DRAT and checked with \texttt{drat-trim}~\cite{dratTrim}, or written in LRAT and checked with the \texttt{lrat-check} tool distributed with \texttt{drat-trim}~\cite{LRAT}. Table~\ref{tab:main} lists the target instances. For $M^3(K_6)$, $M(\KG(6,2))$, $M(\KG(8,2))$ and $M^2(\KG(7,2))$ we also include certificates for a second, independently written encoding, in which acyclicity of $D_c$ is expressed through a transitive-closure relation instead of the function $h$, and which uses no lex-leader constraints. Its symmetry breaking is (S1) alone for $M(\KG(6,2))$ and $M(\KG(8,2))$, (S1) with the sorting part of (S3) for $M^3(K_6)$, and (S1) with a reflection constraint on the inner root and (S4) for $M^2(\KG(7,2))$. Thus each of these four values has a certificate without lex-leader constraints, and for the first three values also one that does not rely on Lemma~\ref{lem:twin}. For $M(\KG(10,2))$, on which the case $m=10$ of Theorem~\ref{thm:KG} rests, we have only the certificate with (S1)--(S4) described below, whose soundness therefore relies on the argument at the end of Section~\ref{sec:enc}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lrrllrl@{}}
\toprule
instance & $|V|$ & $k$ & encoding & constraints & time & certificate \\
\midrule
$M^3(K_6)$ & 55 & 9 & heights & S1--S4 & 73\,s & DRAT, verified \\
 & & & heights & S1--S3 & 101\,s & DRAT, verified \\
 & & & heights & S1--S4 & 134\,s & LRAT, verified \\
 & & & transitive closure & S1, sort & 23\,s & DRAT, verified \\
$M(\KG(6,2))$ & 31 & 5 & levels & S1 & 1.2\,s & DRAT, verified \\
 & & & transitive closure & S1 & 0.3\,s & DRAT, verified \\
$M(\KG(8,2))$ & 57 & 7 & heights & S1--S4 & 5.4\,s & DRAT, verified \\
 & & & transitive closure & S1 & 785\,s & DRAT, verified \\
$M(\KG(10,2))$ & 91 & 9 & heights, 504 cubes & S1--S4 & 2680\,s total & DRAT, all verified \\
$M^2(\KG(7,2))$ & 87 & 7 & heights, 210 cubes & S1--S4 & 1460\,s total & LRAT, all verified \\
 & & & transitive closure, 168 cubes & S1, R, S4 & 5791\,s total & LRAT, all verified \\
\bottomrule
\end{tabular}
\caption{\raggedright Unsatisfiable instances establishing Theorems~\ref{thm:M3K6}, \ref{thm:KG} and~\ref{thm:t2}. ``heights'' is the encoding $F(G,k)$ of Section~\ref{sec:enc}. The $M^3(K_6)$ row with ``S1--S3'' omits the twin constraints. Times are solver CPU times. ``levels'' is the variant of $F(G,k)$ with unary levels $0,\dots,|V|-1$ in place of $h$; ``R'' is a single-vertex reflection constraint $c(w)\le\lfloor k/2\rfloor$ on the root $w$ of the first Mycielski step. For $M(\KG(10,2))$ the certificate uses lex-leader constraints; see the text.}\label{tab:main}
\end{table}

For $M(\KG(10,2))$ we split on the colours of the three pairwise disjoint (hence pairwise adjacent) vertices $\{1,2\},\{3,4\},\{5,6\}$: each of the $9\cdot8\cdot7=504$ injective assignments gives one cube, and the formula consisting of the exactly-one and edge constraints on these three vertices together with the negations of all $504$ cubes is unsatisfiable (checked by a DRAT proof). Every cube is unsatisfiable, with a checked DRAT proof; the largest solver time for a single cube was $41$\,s. Of the $504$ cubes, $280$ are refuted by unit propagation from the symmetry-breaking constraints alone. For $M^2(\KG(7,2))$ we split in the same way on the colours of $\{1,2\},\{3,4\},\{5,6\}$ ($7\cdot6\cdot5=210$ cubes, coverage formula checked); every cube is unsatisfiable with a checked LRAT proof, the largest single-cube time being $72$\,s, and $120$ cubes are refuted by unit propagation from the symmetry-breaking constraints alone. The second certificate for $M^2(\KG(7,2))$ splits on the colours of $\{1,2\}$, $\{3,4\}$ and of the root of the first Mycielski step ($168$ cubes, coverage formula checked), all unsatisfiable with checked LRAT proofs.

As a sanity check we ran the same encodings on graphs with known answers, with the expected outcome in every case: satisfiable for $C_5$ ($k=3$), the circular clique $K_{7/2}$ ($k=4$), $M^2(K_3)$ ($k=5$), $M^3(K_4)$ ($k=7$) and $M^4(K_5)$ ($k=9$), (for the last three, $\cc(M^t(K_{t+1}))\le 2t+\tfrac12$ by~\cite{CHZ}), every satisfying assignment being checked to give an acyclic tight digraph; and unsatisfiable for $K_5$, $M(K_4)$, $M^2(K_4)$, the Gr\"otzsch graph $M^2(K_2)$, $M^3(K_5)$, $M(\KG(5,2))$, $M(\KG(7,2))$ and $M^2(\KG(6,2))$, all covered by~\cite{CHZ,Liu04,ST}.

\section{Odd-chromatic Schrijver graphs}\label{sec:sg}

The Schrijver graph $\SG(n,k)$ is the induced subgraph of $\KG(n,k)$ on the $k$-subsets of $\Z_n$ that contain no two cyclically consecutive elements (stable sets); it is $t$-chromatic with $t=n-2k+2$~\cite{Schrijver}. In this section $n$, $k$ and $t$ always have this meaning, as in~\cite{ST}; they are unrelated to the $n$ and $t$ of the introduction and Sections~\ref{sec:prelim}--\ref{sec:comp}. When $t$ is even, $\cc(\SG(n,k))=t$~\cite{Meunier,ST}. For odd $t$ the situation is different. The graph $\SG(2k+1,k)=C_{2k+1}$ has $\cc=2+1/k$, which is less than $3$ for $k\ge2$. Lih and Liu~\cite{LL} showed $\cc(\SG(n,2))=\chi(\SG(n,2))$ for all $n\ge4$ with $n\ne5$, and Simonyi and Tardos~\cite[Theorem~22]{ST} showed that for fixed odd $t$ one has $\cc(\SG(n,k))\to t-1$ as $n\to\infty$. By the remark following that theorem (see also its proof), $\cc(\SG(n,k))\le t-\frac12$ whenever $n\ge 6\binom{t}{3}+t=(t-1)^3+1$; so $\cc<t$ was known for $n\ge65$ if $t=5$ and for $n\ge217$ if $t=7$ (the theorem as stated gives $\cc<t$ for $n\ge t^3$). Hajiabolhassan and Zhu~\cite{HZ} showed that for every $k$ one has $\cc(\SG(n,k))=\chi(\SG(n,k))$ for all sufficiently large $n$, answering a question of Lih and Liu~\cite{LL}; let $n(k)$ be the least integer such that this holds for all $n\ge n(k)$. Lih and Liu also asked for the value of $n(k)$. Since $\SG(2k+1,k)=C_{2k+1}$, we have $n(k)\ge2k+2$ for $k\ge2$. Moreover $n(2)=6$~\cite{LL}, and $n(k)\le 2k^3-k^2-k+1$ by~\cite[Theorem~3.3 with $s=2$]{AT}. The bound of~\cite{ST} quoted above gives $n(k)\ge2k+t-1$ whenever $t$ is odd and $2k+t-2\ge(t-1)^3+1$, for instance $n(k)\ge2k+4$ for $k\ge31$, $n(k)\ge2k+6$ for $k\ge106$ and $n(k)\ge2k+8$ for $k\ge253$. We use the following homomorphism, which Alm\'asi and Simonyi~\cite[proof of Theorem~7]{AS} used for a different purpose.

\begin{lemma}[{\cite[proof of Theorem~7]{AS}}]\label{lem:delta}
Let $k\ge2$ and $n\ge2k$. The map $\delta:S\mapsto S\setminus\{\max S\}$ (elements of $\Z_n$ represented by $1,\dots,n$, and those of $\Z_{n-2}$ by $1,\dots,n-2$) is a homomorphism $\SG(n,k)\to\SG(n-2,k-1)$. Hence, for fixed $t\ge2$, the value $\cc(\SG(2k+t-2,k))$ is non-increasing in $k\ge1$.
\end{lemma}

\begin{proof}
Let $S$ be a vertex of $\SG(n,k)$ and $m=\max S$. If $m=n$, then $1,n-1\notin S$, so $\delta(S)\subseteq\{2,\dots,n-2\}$; if $m\le n-1$, then $m-1\notin S$, so $\delta(S)\subseteq\{1,\dots,m-2\}\subseteq\{1,\dots,n-3\}$. In both cases $\delta(S)$ is a $(k-1)$-set containing no two consecutive integers and not containing both $1$ and $n-2$, that is, a stable set in $\Z_{n-2}$. If $S\cap T=\emptyset$, then $\delta(S)\cap\delta(T)=\emptyset$, and $\delta(S)\ne\delta(T)$ since both sets are non-empty ($k\ge2$); so $\delta$ maps edges to edges. Finally $(n-2)-2(k-1)+2=n-2k+2$, and $\cc$ does not increase along homomorphisms~\cite{Zhu-survey}.
\end{proof}

For a $(p,q)$-colouring $c$, let $D_c$ have an arc $u\to v$ for every edge $uv$ with $c(v)=c(u)+q$ in $\Z_p$; for $q=1$ this is the tight digraph of Section~\ref{sec:prelim}.

\begin{lemma}\label{lem:pq}
Let $G$ be a graph with at least one edge, and let $p\ge2q\ge2$. Then $\cc(G)<p/q$ if and only if $G$ has a $(p,q)$-colouring $c$ with $D_c$ acyclic.
\end{lemma}

\begin{proof}
Let $c$ be a $(p,q)$-colouring with $D_c$ acyclic. Then $p\ge2q+1$, since for $p=2q$ every edge yields a directed $2$-cycle. Let $M=|V(G)|$, let $\rho:V(G)\to\{0,\dots,M-1\}$ be a bijection with $\rho(u)<\rho(v)$ for every arc $u\to v$, and put $F(v)=Mc(v)+\rho(v)\in\Z_{Mp}$. If $uv$ is an edge with $|c(u)-c(v)|_p\ge q+1$, then $|F(u)-F(v)|_{Mp}\ge M(q+1)-(M-1)=Mq+1$. If $u\to v$ is an arc, then $F(v)-F(u)\equiv Mq+\rho(v)-\rho(u)$ with $1\le\rho(v)-\rho(u)\le M-1$, so $|F(u)-F(v)|_{Mp}\ge\min\{Mq+1,\,M(p-q-1)+1\}=Mq+1$ because $p-q-1\ge q$. Every edge is of one of these two kinds, so $F$ is an $(Mp,Mq+1)$-colouring and $\cc(G)\le Mp/(Mq+1)<p/q$.

Conversely, let $r=\cc(G)<p/q$, and let $f:V(G)\to\mathbb{R}/r\mathbb{Z}$ satisfy $|f(u)-f(v)|_r\ge1$ for every edge $uv$ (for instance $f=c_0/q_0$ for a $(p_0,q_0)$-colouring $c_0$ with $p_0/q_0=r$). Put $g=(p/r)f$, a map to $\mathbb{R}/p\mathbb{Z}$, and let $c(v)=\lfloor g(v)\rfloor\in\Z_p$ and $\varphi(v)=g(v)-c(v)\in[0,1)$. For every edge, $|g(u)-g(v)|_p\ge p/r>q$, hence $|c(u)-c(v)|_p>q-1$; so $c$ is a $(p,q)$-colouring. If $c(v)=c(u)+q$, then $g(v)-g(u)\equiv q+\varphi(v)-\varphi(u)$ with $|\varphi(v)-\varphi(u)|<1$, and $|g(v)-g(u)|_p>q$ forces $\varphi(v)>\varphi(u)$. Thus $\varphi$ strictly increases along the arcs of $D_c$, and $D_c$ is acyclic.
\end{proof}

For $q=1$ and $p=\chi(G)$, Lemma~\ref{lem:pq} is Lemma~\ref{lem:guichard}. Below we need just the ``if'' direction (for the bound $\cc(\SG(13,5))<38/9$); the ``only if'' direction serves for the sanity checks. To search for colourings with acyclic $D_c$ we use the encoding $F(G,k)$ of Section~\ref{sec:enc} with arcs of length $q$; an arc $u\to v$ is a \emph{wrap arc} if $c(u)\ge p-q$, so that $c(v)=c(u)+q-p$. A directed cycle with $L$ arcs and $W$ wrap arcs satisfies $qL=pW$, so $W\ge1$, and a directed path with $L\le|V|-1$ arcs has at most $\lceil(|V|-1)q/p\rceil$ wrap arcs; so $\lceil(|V|-1)q/p\rceil+1$ levels suffice. We add lex-leader constraints~\cite{CGLR} on the colour variables for four generators: the rotation and the reflection of $\Z_n$, which are automorphisms of $\SG(n,k)$, and the rotation $i\mapsto i+1$ and the reflection $i\mapsto -i$ of $\Z_p$; the last one reverses all arcs of $D_c$. These maps send $(p,q)$-colourings with acyclic $D_c$ to $(p,q)$-colourings with acyclic $D_c$, that is, they preserve the projection of the set of solutions onto the colour variables, which is what lex-leader constraints on these variables require. No result below depends on these constraints: every colouring is checked directly, and the refutation for $(22,5)$-colourings of $\SG(9,3)$, described at the end of this section, uses a plain encoding with a single unit clause.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}cl@{}}
\toprule
colour & vertices of $\SG(9,3)$ \\
\midrule
0 & 368\\
1 & 135, 158, 258, 357, 358, 359\\
2 & 157, 257, 259, 579\\
3 & 279, 379, 479\\
4 & 137, 369\\
5 & 136, 138, 168\\
6 & 147, 148, 468\\
7 & 146, 246, 247, 248, 249\\
8 & 268, 269, 469\\
\bottomrule
\end{tabular}
\caption{A $(9,2)$-colouring of $\SG(9,3)$; $abc$ stands for $\{a,b,c\}\subseteq\{1,\dots,9\}$.}\label{tab:sg93}
\end{table}

\begin{theorem}\label{thm:sg5}
$\cc(\SG(9,3))=9/2$. Hence $\cc(\SG(2k+3,k))\le 9/2<5$ for every $k\ge3$, and
\[
\cc(\SG(2k+3,k))=5 \iff k\le 2 .
\]
\end{theorem}

\begin{proof}
Table~\ref{tab:sg93} gives a $(9,2)$-colouring of $\SG(9,3)$, so $\cc(\SG(9,3))\le9/2$. Conversely, every graph $G$ has $\cc(G)=p/q$ for some $p\le|V(G)|$, and $G$ has a $(p',q')$-colouring whenever $p'/q'\ge\cc(G)$~\cite{Vince,Zhu-survey}. If $\cc(\SG(9,3))<9/2$, then, since $|V(\SG(9,3))|=30$ and $22/5$ is the largest fraction below $9/2$ with numerator at most $30$, we would have $\cc(\SG(9,3))\le22/5$, and hence a $(22,5)$-colouring of $\SG(9,3)$. No such colouring exists (see the certificate described at the end of this section). Hence $\cc(\SG(9,3))=9/2$. Lemma~\ref{lem:delta} gives $\cc(\SG(2k+3,k))\le\cc(\SG(9,3))$ for $k\ge3$; for $k=1$ the graph is $K_5$, and for $k=2$ we have $\cc(\SG(7,2))=5$ by~\cite{LL}.
\end{proof}

\begin{theorem}\label{thm:sg7}
$\cc(\SG(13,4))\le13/2$. In particular $\cc(\SG(2k+5,k))\le 13/2<7$ for every $k\ge4$, while $\cc(\SG(2k+5,k))=7$ for $k\le2$.
\end{theorem}

\begin{proof}
$\SG(13,4)$ has a $(13,2)$-colouring; apply Lemma~\ref{lem:delta}. For $k\le2$ use $K_7$ and~\cite{LL}.
\end{proof}

Thus, for $t=7$, whether $\cc(\SG(2k+5,k))<7$ is decided for every $k$ except $k=3$, that is, except for the single graph $\SG(11,3)$ ($77$ vertices). We also found a $(13,3)$-colouring of $\SG(11,4)$, and a $(38,9)$-colouring of $\SG(13,5)$ whose tight digraph is acyclic; hence $\cc(\SG(11,4))\le13/3$ and, by Lemma~\ref{lem:pq}, $\cc(\SG(13,5))<38/9$. By Lemma~\ref{lem:delta} it follows that $\cc(\SG(2k+3,k))\le13/3$ for all $k\ge4$ and $\cc(\SG(2k+3,k))<38/9$ for all $k\ge5$.

\begin{corollary}\label{cor:nk}
$n(k)\ge2k+4$ for all $k\ge3$, and $n(k)\ge 2k+6$ for all $k\ge4$.
\end{corollary}

\begin{proof}
If $\cc(\SG(n,k))<\chi(\SG(n,k))$ then $n(k)\ge n+1$. Apply Theorems~\ref{thm:sg5} and~\ref{thm:sg7} with $n=2k+3$ and $n=2k+5$.
\end{proof}

For $k\ge31$ and $k\ge106$, respectively, these bounds already follow from~\cite{ST} (see above), and for $k\ge253$ the bound from~\cite{ST} is stronger than Corollary~\ref{cor:nk}; Corollary~\ref{cor:nk} is new for $3\le k\le30$ (first bound) and for $4\le k\le105$ (second bound). In particular $n(3)\ge10$ and $n(4)\ge14$, so $n(k)\ge4k-2$ for $2\le k\le4$. For $t=5$ the threshold $n\ge9$ of Theorem~\ref{thm:sg5} is best possible. The data suggest the following.

\begin{conjecture}\label{conj:sg}
Let $k\ge1$ and let $n\ge2k+3$ be odd, so that $t=n-2k+2\ge5$ is odd. Then $\cc(\SG(n,k))<t$ if and only if $n\le4k-3$, that is, if and only if $k\ge(t+1)/2$. Moreover, for every $k\ge3$ the graph $\SG(4k-3,k)$ admits a homomorphism to the circular clique $K_{(4k-3)/2}$, which is the complement of the cycle $C_{4k-3}$.
\end{conjecture}

Since $\cc(\SG(n,k))=\chi(\SG(n,k))$ for even $n$~\cite{Meunier,ST} and $\cc(\SG(2k+1,k))<3$ for $k\ge2$, Lemma~\ref{lem:delta} shows that the first statement of Conjecture~\ref{conj:sg} is equivalent to $n(k)=4k-2$ for all $k\ge2$, and that the second statement implies the ``if'' direction of the first, in the stronger form $\cc(\SG(n,k))\le t-\frac12$. The first statement holds for $t=5$ by Theorem~\ref{thm:sg5}; for $t=7$ it is equivalent to $\cc(\SG(11,3))=7$. For the ``only if'' direction we have no evidence beyond $k\le2$~\cite{LL}: for $k=3$ it asserts $\cc(\SG(n,3))=n-4$ for all odd $n\ge11$, which to our knowledge is known only for $n\ge43$~\cite{AT}. The homomorphism exists for $k=3,4$ (the colourings above). The values $\cc(\SG(2k+1,k))=2+1/k$ and $\cc(\SG(9,3))=9/2$, and the bounds $\cc(\SG(11,4))\le13/3$ and $\cc(\SG(13,4))\le 13/2$, are consistent with the formula $t-1+2/(4k-n+1)$, but this formula is not exact in general, since $\cc(\SG(13,5))<38/9<17/4$.

\paragraph{Certificates.} All colourings above were found with CaDiCaL and checked by an independent program that rebuilds $\SG(n,k)$ from the definition and checks every edge (and, where relevant, acyclicity of the tight digraph). The non-existence of a $(22,5)$-colouring of $\SG(9,3)$ was certified as follows. The formula has the variables $x_{v,i}$ ($v\in V(\SG(9,3))$, $i\in\Z_{22}$), at-least-one and at-most-one constraints for every vertex, the clauses $\neg x_{u,a}\vee\neg x_{v,b}$ for every edge $uv$ and all $a,b\in\Z_{22}$ with $|a-b|_{22}<5$, and the unit clause $x_{v_0,0}$ for one fixed vertex $v_0$ (allowed because colour rotations preserve $(22,5)$-colourings); it has $660$ variables and $34\,285$ clauses, and no other symmetry breaking is used. CaDiCaL refutes it in $21.8$\,s, and the DRAT proof was verified with \texttt{drat-trim}. A second, independently written encoding (at-least-one constraints and the edge clauses only, with the same unit clause) was also refuted, with a DRAT proof. As a check, the tight-cycle formulation reproduces $\cc(C_9)=9/4$, $\cc(\SG(7,2))=5$ and the strict inequalities $\cc(\SG(9,3))<5$ and $\cc(C_9)<5/2$. For $\SG(11,3)$, neither a $7$-colouring with acyclic tight digraph nor a refutation was found within the computations reported here.

\section*{Data availability}
The ancillary files contain the encoder used for Table~\ref{tab:main} (\texttt{myc\_circ.py}), the independent transitive-closure encoders used for the second certificates, the cube generator and cube lists, the coverage formulas, the scripts used to run the solver and the proof checkers, the solver and checker logs, and a manifest giving, for every base formula, its SHA-256 checksum and the exact command line (including all options) that generates it. All formulas are regenerated by the encoders from the command lines given in the logs. The unsatisfiability proofs (several gigabytes compressed) are not included; they can be regenerated with the scripts, and archived copies are available from the author on request. For Section~\ref{sec:sg}, the ancillary files also contain the four colourings used there (of $\SG(9,3)$, $\SG(13,4)$, $\SG(11,4)$ and $\SG(13,5)$, as lists of pairs (set, colour)), the program that checks them, and the encoder, the formula (with its SHA-256 checksum and generating command line) and the solver and \texttt{drat-trim} logs for the $(22,5)$-colouring problem of $\SG(9,3)$.

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.


\begin{thebibliography}{99}
\bibitem{AH} M.~Alishahi and H.~Hajiabolhassan, Circular coloring and Mycielski construction, \emph{Discrete Math.} 310 (2010), 1544--1550; theorem numbers refer to arXiv:0904.1319.
\bibitem{AT} M.~Alishahi and A.~Taherkhani, Circular chromatic number of induced subgraphs of Kneser graphs, \emph{Ars Math.\ Contemp.} 15 (2018), 161--172.
\bibitem{AS} N.~Alm\'asi and G.~Simonyi, Alternating odd cycles and orientations of Kneser-like graphs, arXiv:2508.18487 [math.CO], 2025.
\bibitem{BCDHPS} J.~Bamberg, B.~Corr, A.~Devillers, D.~Hawtin, I.~Pivotto and E.~Swartz, The circular altitude of a graph, \emph{Australas.\ J.\ Combin.} 72 (2018), 357--368.
\bibitem{BdL} A.~Bj\"orner and M.~de Longueville, Neighborhood complexes of stable Kneser graphs, \emph{Combinatorica} 23 (2003), 23--34.
\bibitem{CHZ} G.~J.~Chang, L.~Huang and X.~Zhu, Circular chromatic numbers of Mycielski's graphs, \emph{Discrete Math.} 205 (1999), 23--37.
\bibitem{Chen} P.-A.~Chen, A new coloring theorem of Kneser graphs, \emph{J.\ Combin.\ Theory Ser.\ A} 118 (2011), 1062--1071.
\bibitem{CGLR} J.~Crawford, M.~Ginsberg, E.~Luks and A.~Roy, Symmetry-breaking predicates for search problems, in: \emph{Proc.\ KR'96}, Morgan Kaufmann, 1996, 148--159.
\bibitem{LRAT} L.~Cruz-Filipe, M.~J.~H.~Heule, W.~A.~Hunt Jr., M.~Kaufmann and P.~Schneider-Kamp, Efficient certified RAT verification, in: \emph{CADE 26}, LNCS 10395, Springer, 2017, 220--236.
\bibitem{Fan} G.~Fan, Circular chromatic number and Mycielski graphs, \emph{Combinatorica} 24 (2004), 127--135.
\bibitem{Guichard} D.~R.~Guichard, Acyclic graph coloring and the complexity of the star chromatic number, \emph{J.\ Graph Theory} 17 (1993), 129--134.
\bibitem{HZ} H.~Hajiabolhassan and X.~Zhu, Circular chromatic number of Kneser graphs, \emph{J.\ Combin.\ Theory Ser.\ B} 88 (2003), 299--303.
\bibitem{HZ-Myc} H.~Hajiabolhassan and X.~Zhu, Circular chromatic number and Mycielski construction, \emph{J.\ Graph Theory} 44 (2003), 106--115.
\bibitem{LL} K.-W.~Lih and D.~D.-F.~Liu, Circular chromatic numbers of some reduced Kneser graphs, \emph{J.\ Graph Theory} 41 (2002), 62--68.
\bibitem{Liu04} D.~D.-F.~Liu, Circular chromatic number for iterated Mycielski graphs, \emph{Discrete Math.} 285 (2004), 335--340.
\bibitem{HLiu06a} H.~Liu, On a conjecture of circular chromatic number of Mycielski graphs, \emph{J.\ Math.\ (Wuhan)} 26 (2006), 602--608.
\bibitem{HLiu06b} H.~Liu, Circular chromatic number and Mycielski graphs, \emph{Acta Math.\ Sci.\ Ser.\ B} 26 (2006), 314--320.
\bibitem{Lovasz} L.~Lov\'asz, Kneser's conjecture, chromatic number, and homotopy, \emph{J.\ Combin.\ Theory Ser.\ A} 25 (1978), 319--324.
\bibitem{MaCai} Z.~Ma and J.~Cai, The circular chromatic number of the Mycielski's graph $M^t(K_n)$, preprint, arXiv:0901.2259 [math.CO], 2009.
\bibitem{Meunier} F.~Meunier, A topological lower bound for the circular chromatic number of Schrijver graphs, \emph{J.\ Graph Theory} 49 (2005), 257--261.
\bibitem{Mycielski} J.~Mycielski, Sur le coloriage des graphes, \emph{Colloq.\ Math.} 3 (1955), 161--162.
\bibitem{Schrijver} A.~Schrijver, Vertex-critical subgraphs of Kneser graphs, \emph{Nieuw Arch.\ Wisk.\ (3)} 26 (1978), 454--461.
\bibitem{ST} G.~Simonyi and G.~Tardos, Local chromatic number, Ky Fan's theorem, and circular colorings, \emph{Combinatorica} 26 (2006), 587--626; theorem numbers refer to arXiv:math/0407075v3.
\bibitem{Vince} A.~Vince, Star chromatic number, \emph{J.\ Graph Theory} 12 (1988), 551--559.
\bibitem{Zhu-survey} X.~Zhu, Circular chromatic number: a survey, \emph{Discrete Math.} 229 (2001), 371--410.
\bibitem{CaDiCaL2} A.~Biere, T.~Faller, K.~Fazekas, M.~Fleury, N.~Froleyks and F.~Pollitt, CaDiCaL 2.0, in: \emph{Computer Aided Verification (CAV 2024)}, LNCS 14681, Springer, 2024, 133--152.
\bibitem{dratTrim} N.~Wetzler, M.~J.~H.~Heule and W.~A.~Hunt Jr., DRAT-trim: Efficient checking and trimming using expressive clausal proofs, in: \emph{Theory and Applications of Satisfiability Testing (SAT 2014)}, LNCS 8561, Springer, 2014, 422--429.
\end{thebibliography}
\end{document}